\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=27mm,vmargin=24mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Polynomial Degree Gaps and a Sharp Periodicity Threshold for Integer Sequences}
\newcommand{\VersionDate}{December 26, 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate%
\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25648257}{doi:10.5281/zenodo.25648257}%
\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\allowdisplaybreaks[1]

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Let a polynomial of degree \(k\le N\) take integer values of absolute
value at most \(MN^\gamma\) at \(0,\ldots,N\). For fixed \(M>0\) and
\(\gamma\ge0\), either \(k\le\lfloor\gamma\rfloor\) or
\(N-k=O_\gamma(N\log\log N/\log N)\) for all sufficiently large \(N\).
Binomial polynomials realize both alternatives with \(M=1\).
We prove an explicit bound for variable heights by turning divisibility
at nearby strides into a finite recurrence. Two applications of the
same adjugate eliminate the integer quotients.

The degree gap also determines when a finite difference equation
forces periodicity. Fix \(0<\rho<1\), let \(s\ge1\) and \(a\ge2\)
be integers with \(sa\le(1-\rho)N\), and take \(N/s\) sufficiently
large in terms of \(\rho\). For integer sequences \(c_0,\ldots,c_N\)
bounded in absolute value by an integer \(B\ge0\), vanishing \(a\)-th
differences of stride \(s\) force period \(s\) precisely when
\(N+1\ge s(2B+2)\). The proofs are formalized in Lean~4.
\end{abstract}

\section{Degree and periodicity on a finite interval}
\label{sec:intro}

How large can the degree of \(P\in\mathbb C[X]\) be if its values at
\(0,\ldots,N\) belong to a short interval of integers? We call the
largest absolute sample its \emph{height}. Both \(P\) and the height
bound may vary with \(N\), and we impose no arithmetic condition on
the coefficients or on values outside the interval. We write \(\log\)
for the natural logarithm.

\begin{theorem}[Uniform degree gap]\label{thm:gap}
Let \(N,B\) be positive integers with \(L=\log N\ge128\).
Suppose \(P\ne0\) has degree \(k\le N\), and
\[
 P(j)\in\mathbb Z,\qquad |P(j)|\le B \qquad(0\le j\le N).
\]
With \(A=(\log B)/L\), at least one of the following inequalities holds.
\begin{equation}\label{eq:gap}
 k\le\frac{\log B}{L-8\log L}
 \qquad\text{or}\qquad
 k\ge N-264192(1+A)\frac{N\log L}{L}.
\end{equation}
\end{theorem}

The constant \(264192=129\cdot1024\cdot2\) comes from the parameter
choices in Lemma~\ref{lem:parameters}. We chose them to give an explicit
starting point and did not optimize the constant. Even for \(L\ge128\),
the second lower bound can be nonpositive, in which case \eqref{eq:gap}
excludes no degrees.

\begin{corollary}[Fixed powers]\label{cor:fixed}
Fix \(M>0\) and \(\gamma\ge0\), and put \(g=\lfloor\gamma\rfloor\).
For all sufficiently large \(N\), a polynomial of degree \(k\le N\)
with integer samples of absolute value at most \(MN^\gamma\) satisfies
\begin{equation}\label{eq:fixed}
 k\le g\qquad\text{or}\qquad
 k\ge N-264192(g+2)\frac{N\log\log N}{\log N}.
\end{equation}
The zero polynomial may be included by assigning it degree zero.
\end{corollary}

\begin{example}[Both alternatives occur]\label{ex:sharp}\label{ex:high}
Write \(b_r(X)=\binom Xr=X(X-1)\cdots(X-r+1)/r!\), with \(b_0=1\).
For integers \(0\le g\le N\), the degrees of \(b_g\) and \(b_{N-g}\)
are \(g\) and \(N-g\), yet their integer samples have the same maximum.
For \(0\le j\le N\),
\[
 0\le b_g(j)\le\binom Ng,\qquad
 0\le b_{N-g}(j)\le\binom N{N-g}=\binom Ng\le N^g ,
\]
by monotonicity in the top argument, with both maxima attained at \(N\).

Now fix \(\gamma\ge0\) and take \(g=\lfloor\gamma\rfloor\).
For \(N\ge\max\{1,g\}\), both polynomials meet the height bound with
\(M=1\), since \(N^g\le N^\gamma\). For large \(N\), the high
threshold in \eqref{eq:fixed} exceeds \(g\), since
\(\log\log N/\log N\to0\). Thus \(b_g\) attains the low endpoint
and \(b_{N-g}\), of degree greater than \(g\), must lie in the high
range. Its deficit is just \(g\). This example does not determine the
order of the largest possible deficit in that range.
\end{example}

\paragraph{When does a difference equation force a period?}
For an integer sequence \(c_0,\ldots,c_N\) put
\((\Delta_s c)_i=c_{i+s}-c_i\). We require \(\Delta_s^a c=0\) at
every start \(i\ge0\) with \(i+sa\le N\). We say \(c\) has period
\(s\) if \(\Delta_s c=0\), allowing a smaller period. The question
is whether a bound on the entries forces this first difference to
vanish even when the given order \(a\) is large.

\begin{theorem}[Sharp periodicity threshold]\label{thm:period}\label{cor:smallperiod}
Fix \(0<\rho<1\). Let \(N,s,a\) be positive integers with
\(sa\le(1-\rho)N\) and \(N/s\) sufficiently large in terms of \(\rho\).
For every integer \(B\ge0\), the following are equivalent.
\begin{enumerate}
\item Every integer sequence \(c_0,\ldots,c_N\) with
\(\max_i|c_i|\le B\) and \(\Delta_s^a c=0\) has period \(s\).
\item Either \(a=1\) or \(N+1\ge s(2B+2)\).
\end{enumerate}
\end{theorem}

For \(a\ge2\), the count asks for at least \(2B+2\) samples in
each residue class modulo \(s\). Under this condition the degree
gap reduces the sequence on each class to an affine function.
A nonconstant integer arithmetic progression in \([-B,B]\) can have
at most \(2B+1\) terms. If the count fails, we can place a progression
of step one on the last class and zeros elsewhere. Section~\ref{sec:progressions}
proves this criterion as an application of a more general bound
on the polynomial degree in each residue class.

\paragraph{Comparison with earlier degree bounds.}\label{par:comparison}
Von zur Gathen and Roche~\cite{GR} studied real polynomials taking
exactly two values. In this setting Sun and Wang~\cite[Theorem~1.2]{SW}
obtain a smaller degree deficit, \(O(N^{1/3}(\log N)^{2/3})\),
for nonconstant symmetric Boolean functions.

Cohen, Shpilka and Tal~\cite[Theorems~1 and~2]{CST} study rational
polynomials of degree at most \(N\) with samples in
\(\{0,\ldots,m\}\). To pass to a height bound \(B\), one may subtract
\(b+B\) from a polynomial with samples in any integer interval
\([b,b+2B]\). This preserves the degree with our convention for constants.
For fixed \(\epsilon>0\) and sufficiently
large \(N\) depending on \(\epsilon\), their first theorem gives
degree at most one or at least \(N-4N/\log_2\log_2 N\) when
\(m\le N^{1.475-\epsilon}\). The case \(m=N\) already suffices for
the periodicity implication of Theorem~\ref{thm:period}, as we
explain in Section~\ref{sec:progressions}.

For sufficiently large \(N\), their second theorem allows integers
\[
 1\le d\le 2N/15,\qquad
 m\le\left\lfloor\frac{1}{\sqrt{7d}}
     \left(\frac{N-d}{2d}\right)^d\right\rfloor .
\]
It gives degree at most \(d-1\) or, for fixed \(d\), at least
\(N/3-O_d(\log N)\). To compare on the same range \(m\le MN^\gamma\),
take \(d=\lfloor\gamma\rfloor+1\). The displayed conditions hold
eventually, since \(d>\gamma\) and \((N-d)/(2d)\ge N/(4d)\) for
\(N\ge2d\). Corollary~\ref{cor:fixed} keeps the cutoff \(d-1\) and
gives \(N-O_\gamma(N\log\log N/\log N)\) on the high side for every
fixed \(\gamma\ge0\). Theorem~\ref{thm:gap} also tracks the dependence
on the height when its growth exponent varies.

For comparison with the constant deficit in Example~\ref{ex:high},
Cohen, Shpilka and Tal~\cite[Theorem~4]{CST} also construct, for
each fixed positive integer \(d\) and sufficiently large \(N\),
examples of height \(O_d(N^{d+1/2})\) with \(k>2d\) and deficit
at least a constant times \(\log N\).

\paragraph{Strategy.}
For a prime stride \(r\) and order \(d\) with \(rd>k\), a difference
of order \(d\) is divisible by \(r\). By itself that observation need
not imply vanishing, since the height may far exceed \(r\).
We use many strides in one short interval and eliminate their
quotients simultaneously. The central result,
Theorem~\ref{thm:short}, applies to arbitrary integer sequences and
arbitrary nonzero integer weights. The prime strides enter only in
its application to polynomials. In the reverse direction, Newton
interpolation converts a difference equation into a degree bound,
bringing the gap back into play in Theorem~\ref{thm:period}.

\section{Differences and the finite window}\label{sec:differences}

Write \(c_i=P(i)\) for the integer samples. We may extend any finite
sequence arbitrarily to the right. Let \(E\) be the forward shift
and \(\Delta_h=E^h-1\). For a polynomial \(Q=\sum_j q_jX^j\) we use
\[
 (Q(E)c)_i=\sum_{j=0}^{\deg Q}q_j c_{i+j}.
\]
The zero polynomial acts as zero. We use a relation on a finite
interval only where all the entries it requires are available.
In particular, applying a symbol of degree at most \(a\) to a
relation valid up to \(W\) is safe at each \(t\) with \(t+a\le W\).
The evaluation \(Q\mapsto Q(E)\) respects sums and products.

\begin{lemma}[Locality]\label{lem:locality}\label{lem:weights}
For an integer sequence and \(i+hd\le N\) the value
\[
 (\Delta_h^d c)_i=\sum_{j=0}^d a_j c_{i+hj},\qquad
 a_j=(-1)^{d-j}\binom dj ,
\]
is independent of the extension. All \(a_j\) are nonzero.
If \(|c_j|\le B\) on the window, then
\(|(\Delta_h^d c)_i|\le2^d B\).
\end{lemma}
\begin{proof}
The binomial expansion uses only indices between \(i\) and \(i+hd\).
Each binomial coefficient is positive. The bound follows by induction
since taking one difference at most doubles the previous bound.
\end{proof}

\begin{theorem}[Prime stride]\label{thm:window-congruence}
For a prime \(r\), an integer sequence and \(i+rd\le N\),
\[
 (\Delta_r^d c)_i\equiv(\Delta_1^{rd}c)_i\pmod r.
\]
\end{theorem}
\begin{proof}
In \(\mathbb F_r[X]\) we have
\((X^r-1)^d=(X-1)^{rd}\). Evaluate at \(E\) on any extension
of the reduced sequence. Reduction commutes with differences, and
Lemma~\ref{lem:locality} includes the right endpoint \(i+rd=N\).
\end{proof}

\begin{corollary}\label{cor:stride}
If \(c\) consists of integer samples of a degree \(k\) polynomial,
then \(r\mid(\Delta_r^d c)_i\) whenever \(r\) is prime,
\(i+rd\le N\) and \(k<rd\).
\end{corollary}
\begin{proof}
The unit difference of order \(rd\) vanishes on the polynomial.
\end{proof}
\begin{example}\label{ex:boundary}
For \(P=b_2\), \(N=r=2\), \(i=0\) and \(d=1\), the stride
difference is \(1\). Thus equality \(k=rd\) cannot be allowed.
\end{example}

\begin{lemma}[Height]\label{lem:height}
Under the sample assumptions of Theorem~\ref{thm:gap}, without
the logarithmic restriction, for each integer \(h\ge1\) with
\(hk\le N\) we have \(h^k\le2^k B\).
\end{lemma}
\begin{proof}
For leading coefficient \(a\ne0\), the \(k\)-th unit difference
of \(P\) is the constant \(k!a\). Apply the same identity to
\(P(hX)\). At zero this gives
\((\Delta_h^k c)_0=h^k(\Delta_1^k c)_0\).
The last factor is a nonzero integer. Use Lemma~\ref{lem:locality}.
\end{proof}

\begin{lemma}[From a recurrence to a degree bound]\label{lem:transfer}
Let \(P\ne0\) have degree \(k\) and integer samples \(c\) on
\([0,N]\). Suppose \(0\ne Q\in\mathbb Z[X]\), \(k+\deg Q\le N\)
and \((Q(E)c)_i=0\) for \(0\le i\le k\). Then \(k<\deg Q\).
\end{lemma}
\begin{proof}
Pass to the full sequence \(x_i=P(i)\). All \(k+1\) equations
still hold by the length assumption. We prove the claim for any
complex sequence whose \(k\)-th unit difference is a nonzero
constant \(b\). Taking \(k\) differences of the equations at
the origin gives \(Q(1)b=0\), so \(Q=(X-1)R\) with
\(0\ne R\in\mathbb Z[X]\). This suffices for \(k=0\).
For \(k>0\), apply induction to \(\Delta_1 x\) and \(R\) on the
first \(k\) positions. We obtain \(k-1<\deg R\), as required.
\end{proof}

\section{A recurrence from nearby strides}\label{sec:short}

Suppose that testing an integer sequence at the strides \(p+h_i\)
gives sums divisible by \(p+h_i\). We want a short recurrence even
when the integer quotients are too large to vanish. To separate the
common step \(p\) from its offsets, write each shift as
\(E^{j(p+h_i)}=E^{jh_i}E^{jp}\). The shifts \(E^{jp}\) act on the
sequence first. Only the short shifts \(E^{jh_i}\) enter the matrix.
Multiplying a quotient by its divisor introduces both \(p\) and
\(h_i\), so we include successive powers of \(h_i\) among the columns.

Let \(d,\ell,H\) be nonnegative integers, let \(p\) be a positive
integer and put
\[
 m=(\ell+1)(d+1),\qquad D=mdH,\qquad
 F(Y)=m\,m!\,(1+H)^{\ell(m+1)}Y .
\]
Choose \(m\) distinct integers \(h_i\) from \([0,H]\).
We use the square polynomial matrix
\begin{equation}\label{eq:matrix}
 U_{i,(j,u)}(X)=h_i^u X^{jh_i},
 \qquad 0\le j\le d,\quad 0\le u\le\ell ,
 \qquad f(X)=\det U(X).
\end{equation}
Columns at fixed \(u\) form a \emph{layer}, with \(h_i^0=1\) even
when \(h_i=0\). The bound \(D\) controls how far the determinant
shifts the sequence, while \(F(Y)\) controls the size of the
integers in the elimination.

\begin{theorem}[Simultaneous stride tests]\label{thm:short}
Let \(a_0,\ldots,a_d\) be nonzero integers. For an integer sequence
on \([0,W+d(p+H)]\), suppose that for every \(i\) and \(0\le t\le W\)
the sum
\[
 S_i(t)=\sum_{j=0}^d a_j c_{t+(p+h_i)j}
 \quad\text{satisfies}\quad
 p+h_i\mid S_i(t),\qquad |S_i(t)|\le Y.
\]
Here \(W,Y\) are nonnegative integers. Assume
\begin{equation}\label{eq:tests}
 F(Y)<p^{\ell+1},\qquad 2D+p\le W+1.
\end{equation}
Then \(Q=f^2\) is nonzero, \(\deg Q\le 2D\), and
\[
 (Q(E)c)_n=0\qquad(0\le n,\ n+2D\le W+dp).
\]
\end{theorem}

The strides may be composite. Once the offsets and matrix dimensions
are fixed, \(Q\) is independent of \(p\) and of the weights.

\paragraph{Why use the adjugate twice?}
Put \(V=\operatorname{adj}U\), \(z_i=S_i/(p+h_i)\) and
\(T=\operatorname{diag}(h_i)\). Applying \(V(E)\) to the base
equations leaves an offset term \(V(E)Tz\) alongside \(pV(E)z\).
Comparing successive layers expresses the top component of
\(V(E)T^\ell z\) as \((-p)^\ell\) times the corresponding component
of \(y=V(E)z\). The height bound forces this integer component of
\(y\) to have absolute value less than one. With the top layer zero,
we can move \(T\) through \(U(E)\) by raising the layer index.
A second application of \(V(E)\) then gives a triangular system
for \(f(E)y\). Solving it from the top down produces the factor
\(f(E)^2\) in the recurrence.

\subsection{Why the determinant survives}

\begin{lemma}\label{prop:det}
For distinct offsets, \(f\ne0\).
\end{lemma}
\begin{proof}
Suppose a nonzero row vector \(v\) of polynomials annihilates \(U\)
on the left. Such a vector exists over \(\mathbb Z[X]\) if \(f=0\),
by passing to the fraction field and clearing denominators.
Let \(S\) be its support and let \(b_i,e_i\) be the leading
coefficient and degree of \(v_i\) for \(i\in S\). For each
\(j=0,\ldots,d\), put
\[
 S_j=\{i\in S: e_i+jh_i=\max_{a\in S}(e_a+jh_a)\}.
\]
Taking the coefficient at this maximum in the columns \((j,u)\)
gives
\(\sum_{i\in S_j} b_i h_i^u=0\) for every \(0\le u\le\ell\).
Hence \(|S_j|\ge\ell+2\). Indeed, if there were at most
\(\ell+1\) terms, we could isolate any one index \(a\) by taking
the same weighted sum of the values of
\(\prod_{i\in S_j\setminus\{a\}}(X-h_i)\). This contradicts
\(b_a\ne0\).

For \(j<j'\), \(i\in S_j\) and \(i'\in S_{j'}\), adding the two
inequalities gives
\((j'-j)(h_{i'}-h_i)\ge0\). Delete the largest offset from each
\(S_j\). The remaining sets are pairwise disjoint and miss the
largest offset of \(S\). Thus \(|S|\ge(d+1)(\ell+1)+1\), more
than the number of rows.
\end{proof}

\subsection{Bounds and exact vanishing}

We use both identities \(VU=UV=f I\), with each entry of a matrix
evaluated at \(E\) acting on the sequence in the corresponding column.

\begin{lemma}\label{lem:cost}
The degree of \(f\) is at most \(D\), and each entry of \(V\)
has degree at most \(D-dH\), with zero entries allowed.
If an integer sequence has absolute value at most a nonnegative
integer \(b\) from \(t\) through \(t+D\), applying an entry of
\(V(E)\) at \(t\) gives absolute value at most \(m!(1+H)^{\ell m} b\).
\end{lemma}
\begin{proof}
Each matrix entry shifts by at most \(dH\) and multiplies by a
number of absolute value at most \((1+H)^\ell\). In a determinant
expansion, the shifts add, the multipliers multiply and there are
\(m!\) signed terms. For an adjugate entry one row is replaced by
a coordinate row, saving one shift of length \(dH\) in the bound.
\end{proof}

For the proof of Theorem~\ref{thm:short}, write
\[
 z_i(t)=S_i(t)/(p+h_i),\qquad v_j(t)=a_j c_{t+pj},
 \qquad T=\operatorname{diag}(h_i).
\]
The \(z_i\) are integers with \(p\,\lvert z_i(t)\rvert\le Y\) through \(W\).
Give them arbitrary integer extensions. Let \(L_u v\) place \(v\)
in layer \(u\), setting all other coordinates to zero. By
\eqref{eq:matrix}, throughout \(0\le t\le W\),
\begin{equation}\label{eq:rows}
 U(E)L_u v=(pI+T)T^u z,\qquad 0\le u\le\ell.
\end{equation}

\begin{lemma}\label{lem:lift}
Put \(y=V(E)z\). Its top layer \(y_{j,\ell}\) is zero for every
\(j\) and every \(t\) with \(0\le t\) and \(t+D\le W\).
\end{lemma}
\begin{proof}
Apply \(V(E)\) to \eqref{eq:rows}. Put
\(b_u=(V(E)T^u z)_{j,\ell}\). For \(u<\ell\) the top layer
of \(f(E)L_u v\) vanishes, so \(b_{u+1}=-p b_u\).
Iteration at the same position gives
\[
 (V(E)T^\ell z)_{j,\ell}=(-p)^\ell y_{j,\ell}.
\]
Each component of \(T^\ell z\) has modulus at most
\((1+H)^\ell\lfloor Y/p\rfloor\) through \(W\). By
Lemma~\ref{lem:cost} and summation over the \(m\) components,
\[
 p^{\ell+1}|y_{j,\ell}(t)|
 \le m\,m!\,(1+H)^{\ell(m+1)}Y < p^{\ell+1}.
\]
Integrality forces \(y_{j,\ell}(t)=0\).
\end{proof}

\subsection{A second adjugate and the end of the interval}

\begin{lemma}\label{prop:annihilator}
The sequence \(f(E)^2 v_j\) vanishes at every \(t\ge0\)
with \(t+2D\le W\), for every \(0\le j\le d\).
\end{lemma}
\begin{proof}
Let \(R\) raise layers by one, inserting zero in layer zero
and discarding layer \(\ell\). For \(t+dH+D\le W\) we have
\(U(E)Ry=TU(E)y\), since all discarded terms use top-layer values
covered by Lemma~\ref{lem:lift}. The relation \(U(E)y=f(E)z\)
and \eqref{eq:rows} for \(u=0\) now give
\[
 U(E) f(E) L_0 v
 = (pI+T) f(E) z = U(E)(pI+R)y .
\]
Apply \(V(E)\) once more, using its degree bound \(D-dH\).
The successive upper bounds on admissible starts are
\[
 W \xrightarrow{\,V(E)\,} W-D
   \xrightarrow{\,U(E)\,} W-D-dH
   \xrightarrow{\,V(E)\,} W-2D .
\]
Thus for \(t+2D\le W\), writing \(w=f(E)y\), we obtain
\[
 f(E)^2 L_0v = (pI+R)w.
\]
On this range \(w_{j,\ell}=0\) by Lemmas~\ref{lem:cost}
and~\ref{lem:lift}. The equations \(0=p w_{j,u}+w_{j,u-1}\)
for \(u=\ell,\ldots,1\) force all lower layers to vanish.
Layer zero gives the desired conclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:short}]
The determinant and degree assertions follow from
Lemmas~\ref{prop:det} and~\ref{lem:cost}.
By Lemma~\ref{prop:annihilator} and \(a_j\ne0\),
\((Q(E)c)_{t+pj}=0\) for \(0\le t\le W-2D\).
These translates cover every integer up to \(dp+W-2D\),
since \(p\le W-2D+1\). Indeed, use \(j=\lfloor n/p\rfloor\)
until that exceeds \(d\), and use \(j=d\) thereafter.
Figure~\ref{fig:coverage} shows how the available positions fit
together.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.54cm,y=.60cm,font=\small]
\foreach \i in {0,...,21} {\draw[black!45] (\i,.10)--(\i,-.10);}
\draw[black!70] (0,0)--(21,0);
\foreach \i in {0,5,10,15,21} {\node[below] at (\i,-.08) {\(\i\)};}
\foreach \j in {0,...,3}{
 \pgfmathtruncatemacro{\a}{5*\j}
 \pgfmathtruncatemacro{\b}{\a+6}
 \pgfmathtruncatemacro{\y}{4-\j}
 \node[left] at (-.35,\y) {\(j=\j\)};
 \draw[ink,very thick] (\a,\y)--(\b,\y);
 \foreach \i in {\a,...,\b} {\fill[ink] (\i,\y) circle (2pt);}
 \ifnum\j<3
   \draw[dashed,black!70] (\b-1,\y-.12)--(\b-1,\y-.88);
   \draw[dashed,black!70] (\b,\y-.12)--(\b,\y-.88);
 \fi
}
\end{tikzpicture}
\caption{Covering example with \(d=3\), \(p=5\), \(W-2D=6\). Dots mark
valid starts. Dashed lines join shared starts. The proof also allows
adjacent intervals without overlap.}
\label{fig:coverage}
\end{figure}

\section{A finite forbidden interval}

\begin{theorem}\label{thm:finite-gap}
Suppose the sample and degree hypotheses of Theorem~\ref{thm:gap}
hold, with no lower bound on \(\log N\).
Use \(p,d,\ell,H,m,D,F\) as in Section~\ref{sec:short}.
If \([p,p+H]\) contains at least \(m\) primes and
\[
 F(2^d B)<p^{\ell+1},\qquad 2D+p+d(p+H)\le N+1,
\]
then \(k<dp\) implies \(k<2D\).
\end{theorem}
\begin{proof}
Choose \(m\) distinct primes \(p+h_i\) in the interval.
Set \(W=N-d(p+H)\ge0\). Each prime \(r=p+h_i\) satisfies
\(rd\ge pd>k\). For the weights of Lemma~\ref{lem:weights},
the stride tests of Theorem~\ref{thm:short} hold with \(Y=2^d B\)
by Corollary~\ref{cor:stride} and the difference bound.
We obtain a nonzero recurrence of degree at most \(2D\).
Here \(W\ge2D\), so \(k+2D\le W+dp\le N\).
All first \(k+1\) starts are available, and
Lemma~\ref{lem:transfer} gives \(k<\deg Q\le2D\).
\end{proof}

\section{Choosing the parameters}

Write \(L=\log N\), \(T=\log L\) and \(A=\log B/L\). Throughout this
section \(L\ge128\). In particular,
\[
  1\le T,\qquad 8T<L,\qquad L^7\le N.
\]
Indeed, \(\log(L/16)\le L/16-1\) and \(\log16<4\) give the middle
inequality, and \(7T<L\) gives the last. We need a base stride large
enough to keep the number of rows small. At the same time, the
differences between the strides must be small enough to control the
delay. We first find the strides by averaging over short intervals.

\begin{lemma}\label{lem:prime-window}
If \(64L^2\le x\), \(64x+2\le N\) and \(H\) is an integer with
\(H\ge L^2\), there is a prime \(p\in(x,64x]\) for which
\([p,p+H]\) contains more than \(L/128\) primes.
\end{lemma}

\begin{proof}
For \(\vartheta(y)=\sum_{q\le y,\ q\ \mathrm{prime}}\log q\) we use the
elementary Chebyshev bounds, in the forms proved in Mathlib as
\texttt{Chebyshev.theta\_ge'} and
\texttt{Chebyshev.theta\_le\_log4\_mul\_x}. For \(y\ge1\) they give
\[
 (y-1)\log 2-\log(y+2)-2\sqrt y\log y
 \ \le\ \vartheta(y)\ \le\ y\log 4.
\]
We have \(\sqrt{64x}\,L\le x\), \(\log(64x+2)\le L\le x\),
\(\log 2>1/2\) and \(\log 4\le3\). Thus
\(\vartheta(64x)-\vartheta(x)\ge4x\). If \(s\) counts the primes in
\((x,64x]\), this yields \(sL\ge4x\).

Group these primes \(q\) by \(\lfloor q/H\rfloor\). There are at most
\(t=\lfloor64x/H\rfloor+1\) groups, with \(tL^2\le65x\). If each
group contained at most \(L/128\) primes, we would have
\(sL\le65x/128\). Take \(p\) to be the least prime in a group exceeding
that bound on the group size. All its members lie in \([p,p+H]\).
\end{proof}

\begin{lemma}\label{lem:parameters}
For integers \(0\le k\le N\) and \(B\ge1\), suppose that
\[
 k<N-264192(1+A)\frac{NT}{L}.
\]
There are nonnegative integers \(d,\ell,p,H\) with \(p>0\) and \(k<dp\) such that,
writing \(m=(\ell+1)(d+1)\) and \(D=mdH\), the interval \([p,p+H]\)
contains at least \(m\) primes and
\[
 \begin{aligned}
 m\,m!\,(1+H)^{\ell(m+1)}2^d B&<p^{\ell+1},\\
 2D+p+d(p+H)&\le N+1,\qquad 2D\le L^6 .
 \end{aligned}
\]
\end{lemma}

\begin{proof}
Choose
\[
 \ell=\lfloor 2A\rfloor+1,\qquad
 x=\frac{1024\,\ell TN}{L},\qquad H=\lceil L^2\rceil .
\]
Then \(\log B\le\ell L/2\) and \(1\le\ell\le2(1+A)\).
Since \(264192=129\cdot1024\cdot2\), our assumption gives
\(k+129x\le N\). Also \(xL\ge N\ge L^7\), so \(x\ge L^6\).
In particular \(64L^2\le x\) and \(64x+2\le N\).
Choose \(p\) by Lemma~\ref{lem:prime-window} and set
\(d=\lfloor k/p\rfloor+1\). We have \(k<dp\le k+p\), hence
\(dx\le2N\) and \((d+1)x\le3N\). It follows that
\[
  mx\le 6\ell N,\qquad 128mT\le L.
\]
The second inequality follows on multiplying the first by \(128T\)
and using \(1024\ell TN=xL\). Thus there are enough primes.

For the height test, \(pL\ge N\) gives \(\log p\ge L-T\).
Use \(d\le m\le L\), \(1+H\le L^3\), \(m!\le m^m\) and
\(\log 2\le T\). Taking logarithms and using \(8T<L\) in the final step gives
\[
 \begin{aligned}
 (m+1)\log m+\ell(m+1)\log(1+H)+d\log2+\log B
 &\le 9\ell mT+\log B\\
 &\le (9/128+1/2)\ell L\\
 &<(\ell+1)\log p .
 \end{aligned}
\]

Finally \(D\le L^5\), so \(2D+dH\le3L^5\le L^6\le x\).
The full window fits since
\[
  2D+p+d(p+H)\le x+k+2p\le k+129x\le N .
\]
\end{proof}

\begin{lemma}\label{lem:small-degree}
Let \(0\le k\le N\) and \(B\ge1\) be integers. Suppose \(k\le L^6\)
and \(h^k\le 2^k B\) for every positive integer \(h\) with \(hk\le N\).
Then \(k\le\log B/(L-8T)\).
\end{lemma}

\begin{proof}
For \(k=0\) this follows from \(\log B\ge0\). Otherwise take the largest
admissible stride \(h=\lfloor N/k\rfloor\). Then \(h\ge1\) and
\(N\le 2kh\). Since \(\log k\le6T\) and \(\log 2\le T\),
\[
 k(L-8T)\le k(\log h-\log 2)\le\log B .
\]
Divide by \(L-8T>0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
If the upper range fails, Lemma~\ref{lem:parameters} supplies all the
parameters for Theorem~\ref{thm:finite-gap}. We obtain
\(k<2D\le L^6\). Lemma~\ref{lem:height} supplies the stride bound in
Lemma~\ref{lem:small-degree}, which proves the lower range.
\end{proof}

\section{Rounding the low endpoint}

\begin{lemma}\label{lem:power}
Given \(M>0\) and \(\gamma\ge0\), let \(g=\lfloor\gamma\rfloor\).
For all sufficiently large \(N\), with \(L=\log N\),
\[
  \log M+\gamma L<(g+1)(L-8\log L).
\]
\end{lemma}
\begin{proof}
The quantity \((\log M)/L+8(g+1)(\log L)/L\) tends to zero.
It is eventually less than the positive number \(g+1-\gamma\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fixed}]
The zero case is immediate. Otherwise take \(B\) to be the largest
absolute sample value. It is positive by the nonzero unit difference
in Lemma~\ref{lem:height}. By Lemma~\ref{lem:power},
\(\log B\le\log M+\gamma L<(g+1)(L-8\log L)\).
For large enough \(N\) the first bound in \eqref{eq:gap}
therefore gives \(k<g+1\). In the second bound we can use
\(1+A\le g+2\). This proves \eqref{eq:fixed}.
\end{proof}

\section{From finite recurrences to periodicity}\label{sec:progressions}

Throughout this section we work with integer sequences, except
for one real counterexample. Difference equations hold at every valid
start, including the last.
On one residue class modulo \(s\), the equation
\(\Delta_s^a c=0\) gives a polynomial of degree at
most \(a-1\) by Newton interpolation. When \(a\) grows, this alone
says little about the shape of the sequence. The margin
\(sa\le(1-\rho)N\) excludes the high degrees in
Corollary~\ref{cor:fixed}, leaving a bound determined by the height.
We first prove this for every fixed power of \(N/s\).

\begin{theorem}\label{thm:stride-rigidity}
Fix \(\gamma\ge0\), \(M>0\) and \(0<\rho\le1\).
There is an integer \(T_0\) such that the following holds for
all positive integers \(N,s,a\) with \(sT_0\le N\).
Let \(c_0,\ldots,c_N\) be integers satisfying
\[
 sa\le(1-\rho)N,\qquad
 \max_{0\le i\le N}|c_i|\le M(N/s)^\gamma,\qquad
 \Delta_s^a c=0 .
\]
Write \(g=\lfloor\gamma\rfloor\). For every \(0\le r<s\), the values
\(c_{r+sj}\), indexed by \(0\le j\le\lfloor(N-r)/s\rfloor\),
agree with a polynomial in \(j\) of degree at most \(g\).
In particular \(\Delta_s^{g+1}c=0\).
\end{theorem}

\paragraph{Why integrality matters.}\label{par:integrality}
Over the reals, take \(N\ge4\), \(s=M=1\), \(a=2\), \(\rho=1/2\),
\(\gamma=0\) and \(c_i=i/N\). Then \(2\le N/2\), \(0\le c_i\le1\)
and all second differences vanish. The first differences are
\(1/N>0\), contrary to the conclusion with \(g=0\).

\begin{lemma}[Finite Newton interpolation]\label{lem:newton}
For integers \(x_0,\ldots,x_n\), define
\[
 P_x(X)=\sum_{j=0}^n(\Delta_1^j x)_0 b_j(X),
\]
where \(b_j\) is the normalized falling factorial of Example~\ref{ex:sharp}.
Then \(P_x(i)=x_i\) for \(0\le i\le n\).
For any integer \(k\ge0\), if \(\Delta_1^{k+1}x=0\), its degree is at most \(k\).
Conversely, such a polynomial representation implies
\(\Delta_1^{k+1}x=0\).
\end{lemma}
\begin{proof}
At \(i\), all terms with \(j>i\) vanish. The others give the
binomial expansion of \(E^i=(1+\Delta_1)^i\) at the origin.
If the difference of order \(k+1\) vanishes at all valid starts,
every difference of order \(j\) with \(k+1\le j\le n\) vanishes
at zero by applying the remaining \(j-k-1\) differences.
The converse follows by taking differences of the polynomial.
\end{proof}

\begin{lemma}\label{lem:slack}
Fix \(\gamma,M,\rho\) as in Theorem~\ref{thm:stride-rigidity}.
For all sufficiently large \(n\), if integers \(x_0,\ldots,x_n\) satisfy
\(\Delta_1^{k+1}x=0\), \(k+1\le(1-\rho/2)n\) and
\(\max_i |x_i|\le M n^\gamma\) on \([0,n]\),
then \(P_x\) has degree at most \(g=\lfloor\gamma\rfloor\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:newton} the degree is at most \(k\).
For large \(n\),
\(264192(g+2)\log\log n/\log n<\rho/2\).
The high alternative in Corollary~\ref{cor:fixed} is then impossible.
\end{proof}

\begin{lemma}\label{lem:residue}
For integers \(N,s,a,r,T\) with \(a\ge1\), suppose
\(0\le r<s\), \(s(T+1)\le N\),
\(T\ge2\), \(\rho T\ge4\), \(0<\rho\le1\) and
\(sa\le(1-\rho)N\). With \(n=\lfloor(N-r)/s\rfloor\),
\[
 T\le n,\qquad N/s\le2n,\qquad a\le(1-\rho/2)n .
\]
\end{lemma}
\begin{proof}
The length hypothesis gives \(r+sT\le N\). Also \(N/s<n+2\)
since \(r<s\). Now \(n\ge2\), and
\(a\le(1-\rho)(n+2)\le(1-\rho/2)n\) by \(\rho n\ge4\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stride-rigidity}]
Choose \(T\) satisfying Lemma~\ref{lem:residue} and large enough
for Lemma~\ref{lem:slack} with multiplier \(M2^\gamma\).
Take \(T_0=T+1\). Fix a residue \(r\) and define
\(x_j=c_{r+sj}\) for \(j\le n=\lfloor(N-r)/s\rfloor\).
Taking unit differences on \(x\) agrees with taking stride \(s\)
differences on \(c\) at the corresponding starts. Hence
\(\Delta_1^a x=0\). The height is at most \(M2^\gamma n^\gamma\)
by Lemma~\ref{lem:residue}. Apply Lemma~\ref{lem:slack}
with \(k=a-1\). Finally, any \(i\) with \(i+s(g+1)\le N\)
can be written as \(r+sj\) with \(0\le r<s\) and \(j+g+1\le n\).
The converse in Lemma~\ref{lem:newton} gives vanishing there.
\end{proof}

\subsection{The shortest residue class}

\begin{lemma}\label{lem:obstruction}\label{ex:center}
Let \(s\ge1\), \(a\ge2\), \(B\ge0\) be integers and \(N\ge2s\).
If \(N+1<s(2B+2)\), there is an integer sequence on \([0,N]\) of
height at most \(B\) with \(\Delta_s^a c=0\) and \(\Delta_s c\ne0\).
\end{lemma}
\begin{proof}
Use only the residue \(s-1\), setting
\[
 c_{s-1+sj}=j-B\quad (s-1+sj\le N),\qquad c_i=0
 \quad (i\not\equiv s-1\pmod s).
\]
On this residue, \(s(j+1)\le N+1<s(2B+2)\) gives \(j\le2B\).
Thus all entries lie in \([-B,B]\). The first difference is one
on the chosen residue and zero elsewhere, so all differences of
order at least two vanish. In particular the start \(s-1\) gives
a nonzero difference since \(2s-1\le N\).
\end{proof}

\noindent
For \(s=1\), \(a=2\), \(B\ge2\) and \(N=2B\), this gives
\(-B,-B+1,\ldots,B\), one sample short of the threshold,
even with \(sa\le N/2\).

\begin{proof}[Proof of Theorem~\ref{thm:period}]
Take \(N/s\ge2\) large enough for
Theorem~\ref{thm:stride-rigidity} with \(M=\gamma=1\).
The case \(a=1\) is immediate. For \(a\ge2\), necessity follows from
Lemma~\ref{lem:obstruction}. Conversely suppose \(N+1\ge s(2B+2)\).
If \(B=0\), the sequence is zero. Otherwise \(B\le N/s\), so
Theorem~\ref{thm:stride-rigidity} gives an affine polynomial on
each residue. For \(0\le r<s\), we have \(r+s(2B+1)\le N\), hence
\(n=\lfloor(N-r)/s\rfloor\ge2B+1\). A polynomial of degree one
would give \(n\le2B\) by Lemma~\ref{lem:height} with \(h=n\).
Thus every residue is constant, as required.
\end{proof}

\paragraph{An alternative proof of sufficiency.}\label{par:alternative}
For the count \(N+1\ge s(2B+2)\), the earlier degree bound of
Cohen, Shpilka and Tal~\cite[Theorem~1]{CST} also suffices.
Fix a residue \(r\) and put \(x_j=c_{r+sj}\) for \(0\le j\le n\)
as above. The Newton formula in Lemma~\ref{lem:newton} has integer
differences and rational basis polynomials. Hence \(Q=P_x+B\)
has rational coefficients. By Lemmas~\ref{lem:newton}
and~\ref{lem:residue},
\[
 \deg Q\le a-1<(1-\rho/2)n,\qquad
 Q(j)=x_j+B\in\{0,\ldots,2B\},\qquad 2B<n.
\]
Taking \(\epsilon=0.475\) gives \(n^{1.475-\epsilon}=n\).
The cited theorem therefore gives degree at most one or at least
\(n-4n/\log_2\log_2 n\). For large \(n\) the latter exceeds
\((1-\rho/2)n\). Thus \(P_x\) is affine and the same height
argument gives constancy. Lemma~\ref{lem:residue} makes the
length requirement uniform in \(s\).

The Lean proof of this second argument derives the needed degree
bound independently. For every fixed \(1\le\gamma<2\) and \(M>0\),
Corollary~\ref{cor:fixed} gives the same alternative at height
\(Mn^\gamma\). Indeed \(g=1\) and
\[
 792576\,\frac{n\log\log n}{\log n}
 \le \frac{4n}{\log_2\log_2 n}
\]
eventually, since \((\log\log n)^2/\log n\to0\).
The shifted samples require only \(M=\gamma=1\).
Theorem~\ref{thm:stride-rigidity} treats all fixed powers, including
those allowing higher degrees.

\begin{example}[A short sequence at equality]\label{ex:short}
The lower bound on \(N/s\) matters. Take \(s=1\), \(N=5\),
\(a=3\), \(B=2\) and \(\rho=2/5\). We have \(sa=(1-\rho)N\)
and \(N+1=s(2B+2)\), yet
\[
 (1,-1,-2,-2,-1,1)
\]
has vanishing third differences and is nonconstant.
\end{example}

\begin{corollary}[Complex recurrence symbols]\label{cor:divisor}
For integer sequences, the conclusion of Theorem~\ref{thm:stride-rigidity} and the
sufficient condition for periodicity in Theorem~\ref{thm:period}
still hold if we replace \(\Delta_s^a c=0\) by \(J(E)c=0\)
on all valid starts for a complex polynomial \(J\mid(X^s-1)^a\).
\end{corollary}
\begin{proof}
Write \((X^s-1)^a=RJ\). Since \(\deg R+\deg J=sa\), every
position needed to apply \(R(E)\) to \(J(E)c\) at an admissible
start lies in the given range of the recurrence.
\end{proof}

The interval hypothesis remains \(sa\le(1-\rho)N\).
The necessity argument in Theorem~\ref{thm:period} uses the full
difference equation and gives no converse for an individual divisor.

\clearpage
\section{Formalization}\label{sec:lean}

The repository is
\url{https://github.com/ixixi/polynomial-degree-gaps}.
The table lists entry points in the namespace \texttt{PolynomialDegreeGaps}.
For \texttt{Seq} \(=\mathbb N\to\mathbb Z\), \texttt{Samples} requires agreement
only through \(N\), and \texttt{Vanishes} includes the last valid start.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration \\
\midrule
Theorem~\ref{thm:gap} & \texttt{degree\_dichotomy\_of\_log} \\
Corollary~\ref{cor:fixed}, Example~\ref{ex:sharp} &
\texttt{fixed\_power}, \texttt{sharp\_at\_power} \\
Example~\ref{ex:high} & \texttt{high\_binomial}, \texttt{both\_branches} \\
Theorem~\ref{thm:period} & \texttt{period\_of\_count}, \texttt{forced\_period\_iff} \\
Comparison in Section~\ref{sec:intro} & \texttt{center\_interval}, \texttt{range\_growth} \\
Theorem~\ref{thm:window-congruence} & \texttt{window\_congruence} \\
Lemmas~\ref{lem:height}, \ref{lem:transfer} &
\texttt{Samples.height\_bound}, \texttt{transfer} \\
Theorem~\ref{thm:short} & \texttt{short\_recurrence} \\
Lemmas~\ref{prop:det}, \ref{lem:lift}, \ref{prop:annihilator} &
\texttt{design\_det}, \texttt{Rows.top\_zero}, \texttt{Rows.eliminate} \\
Theorem~\ref{thm:finite-gap} & \texttt{finite\_gap} \\
Lemmas~\ref{lem:prime-window}, \ref{lem:parameters} &
\texttt{Params.prime\_window}, \texttt{Params.parameters} \\
Lemma~\ref{lem:newton} & \texttt{newton\_samples}, \texttt{newton\_degree}, \texttt{Samples.vanish} \\
Theorem~\ref{thm:stride-rigidity} and its hypothesis &
\texttt{stride\_rigidity}, \texttt{real\_obstruction} \\
Alternative proof of sufficiency &
\texttt{affine\_gap}, \texttt{period\_via\_affine} \\
Lemma~\ref{lem:obstruction}, Example~\ref{ex:short} &
\texttt{period\_obstruction}, \texttt{small\_sample\_failure} \\
Corollary~\ref{cor:divisor} & \texttt{Kills.vanish} \\
\bottomrule
\end{tabular}
\end{center}

The lemmas \texttt{act\_local} and \texttt{applyMat\_local} handle finite
windows for polynomials and polynomial matrices. The final argument
uses \texttt{Vanishes.of\_slices} to recover all starts from the residue classes.
Run \texttt{lake build} with Lean~4.35.0 and Mathlib
\texttt{56a005855ea1}. The file \texttt{checks/Audit.lean} displays
types, proof terms and axiom dependencies.

\paragraph{Acknowledgments and AI assistance.}
The author thanks the contributors to Lean and Mathlib.
OpenAI Codex (\mbox{GPT-6.3 Astra}) helped develop the arguments from research notes,
implemented and checked the Lean proofs, consulted the cited literature
and prepared the English manuscript and diagram.

\end{document}